\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rational plane curves with many ordinary real multiple points},
  pdfsubject={Counterexamples to a conjecture of Dimca, Harbourne and Sticlaru}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\FF}{\mathbb F}
\newcommand{\Gm}{\CC^\times}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathcal A}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Span}{span}

\allowdisplaybreaks[2]

\title[Ordinary real multiple points on rational plane curves]{Rational plane curves with many\\ ordinary real multiple points}
\author{Zixuan Ye}
\date{December 2026}

\begin{document}
\begin{abstract}
For each fixed integer $h\geq 3$ we construct real rational plane curves
of arbitrarily large degree $d$ with only nodes and ordinary $h$-fold
points over $\CC$. All the $h$-fold points have $h$ real branches,
and their number is asymptotic to
$d\log d/(2h^2\log\log d)$ along the constructed sequence.
For $h=3$ this disproves the positivity conjecture for $\sigma_2$
of Dimca, Harbourne and Sticlaru even for curves with only nodes and
ordinary triple points. The construction identifies orbits in different
fibers of a cyclic covering and separates their tangent directions
before projecting to the plane. We also give a direct polynomial
counterexample of degree $26180$ if other singularities are allowed.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $C\subset\PP^2_{\CC}$ be a reduced irreducible singular curve of
degree $d$. Write $m_1,\ldots,m_r$ for its multiplicities at all proper
and infinitely near singular points. Thus we blow up singular points
of the successive strict transforms until the strict transform is smooth,
recording the multiplicity at each center. Following Dimca, Harbourne
and Sticlaru~\cite{DHS}, set
\begin{equation}\label{eq:H}
 H(C)=\frac{d^2-\sum_{j=1}^r m_j^2}{r},
 \qquad
 \sigma_2(C)=d^2-\sum_{j=1}^r(m_j^2-2)=r\bigl(H(C)+2\bigr).
\end{equation}
The numerator of $H(C)$ is the self-intersection of the final strict
transform. Harbourne's question on the threshold $-2$
\cite{Harbourne}, formulated in \cite[Question~1.9]{DHS}, asks
whether $H(C)\leq-2$ is possible over $\CC$.
Conjecture~1.14 of \cite{DHS} asserts that $\sigma_2(C)>0$ for every
such curve. We construct curves with $\sigma_2(C)<0$.

The relevant form of adjunction for a rational curve is
\begin{equation}\label{eq:adj}
 \sum_{j=1}^r m_j(m_j-1)=(d-1)(d-2), \qquad
 \sigma_2(C)=3d-2-\sum_{j=1}^r(m_j-2).
\end{equation}
These identities are the rational case of \cite[Theorem~1.16 and
Corollary~1.21]{DHS}. Indeed, at a blowup $\pi$ with exceptional
curve $E$, the strict transform of a curve $B$ of multiplicity $m$
at the center has class $\pi^*B-mE$, and the canonical class changes
from $K$ to $\pi^*K+E$. Since $E^2=-1$ and pullbacks are orthogonal
to $E$, adjunction gives a drop of $m(m-1)/2$ in arithmetic genus
\cite[Chapter~V, \S\S 1, 3]{Hartshorne}. The genus starts at
$(d-1)(d-2)/2$ and ends at zero. Substitution in \eqref{eq:H}
gives the second identity.

\begin{definition}
An \emph{ordinary $h$-fold point} has $h$ smooth local branches
with pairwise distinct tangent lines. For a real curve we call such
a point \emph{totally real} if the point and each individual branch
are defined over $\RR$. Write $N_j(C)$ for the number of ordinary
$j$-fold points over $\CC$, with $N_2(C)$ counting nodes.
\end{definition}

One blowup separates the branches of an ordinary point. In particular,
if a rational curve has only nodes and ordinary triple points, then
$\sigma_2(C)=3d-2-N_3(C)$. Dimca, Harbourne and Sticlaru
\cite[Remark~1.24 and the discussion following it]{DHS} singled out
this case as a possible source of counterexamples. Our construction
gives an unbounded ratio $N_3(C)/d$ in this class.

\begin{theorem}\label{thm:main}
For every fixed integer $h\geq3$ there is a sequence of geometrically
integral plane curves $C$ defined over $\RR$, with normalization
$\PP^1_{\RR}$ and degrees $d$ tending to infinity, such that
\begin{enumerate}
\item every singularity of $C_{\CC}$ is a node or an ordinary
$h$-fold point,
\item all the $h$-fold points are totally real, and
\item along the sequence,
\begin{equation}\label{eq:main}
 N_h(C)\sim \frac{1}{2h^2}\,\frac{d\log d}{\log\log d}.
\end{equation}
\end{enumerate}
There is no reality requirement on the nodes.
\end{theorem}

\begin{corollary}\label{cor:sigma}
For each $h\geq3$, the curves of Theorem~\ref{thm:main} satisfy
\[
 \frac{\sigma_2(C)}{d}\longrightarrow-\infty,\qquad
 H(C)=-2-\left(\frac{h-2}{h^2}+o(1)\right)
                \frac{\log d}{d\log\log d}.
\]
In particular, Conjecture~1.14 of \cite{DHS} fails already for
$h=3$, and Question~1.9 of \cite{DHS} has an affirmative answer.
\end{corollary}
\begin{proof}
By \eqref{eq:adj},
\[
 \sigma_2(C)=3d-2-(h-2)N_h(C),\qquad
 r=\binom{d-1}{2}-\left(\binom h2-1\right)N_h(C).
\]
Now $r\sim d^2/2$ by \eqref{eq:main}. Apply \eqref{eq:H}.
\end{proof}

Orevkov~\cite[Proposition~1(a)]{Orevkov} constructed a rational
decic with twelve ordinary triple points, disproving
\cite[Conjecture~1.6]{DHS}. Those points exhaust the arithmetic
genus of the decic and give $\sigma_2=16$. In our examples the nodes
account for almost all of the arithmetic genus. Each node contributes
zero to the last sum in \eqref{eq:adj}, so even a vanishing proportion
of higher multiple points can force $\sigma_2<0$. The blowup surfaces
vary with $C$. This leaves open the classical bounded negativity
conjecture on a fixed smooth complex projective surface.

\subsection*{Construction}
Section~\ref{sec:short} gives a separate counterexample using four
coprime integers. The map $t\mapsto t^D$ has fibers that decompose
as products of sets of roots. On each of four fibers a second
coordinate forgets one factor, while its derivative recovers that
factor. To keep the multiplicity equal to a fixed $h$, we instead
identify orbits of size $h$ in one factor at a time.
The main issue is to preserve these identifications while making
the parametrization unramified, including at zero and infinity.
Sections~\ref{sec:arithmetic} and~\ref{sec:space} do this by arranging
two consecutive exponents at each end of a Laurent linear system.
Section~\ref{sec:plane} projects the resulting curve to the plane
and controls all additional singularities. Section~\ref{sec:count}
gives the asymptotics.

\section{A direct counterexample with four factors}\label{sec:short}

\begin{proposition}\label{prop:short}
Set $(a_1,a_2,a_3,a_4)=(9,11,14,17)$ and $D=\prod_i a_i=23562$.
The projective closure of the image of
\begin{equation}\label{eq:short}
 X=t^D,\qquad Y=\sum_{i=1}^4 10^{4(i-1)}(X-i)t^{D/a_i}
\end{equation}
is an integral rational plane curve of degree $26180$ with
$\sigma_2(C)\leq-52$.
\end{proposition}

\begin{proof}
For $c\ne0$, the $D$ points of $X=c$ are in bijection with the tuples
\[
 (u_1,u_2,u_3,u_4),\qquad u_i=t^{D/a_i},\qquad u_i^{a_i}=c.
\]
Indeed, starting with one $D$-th root of $c$, multiplying it by
$\exp(2\pi\mathrm{i}j/D)$ multiplies $u_i$ by
$\exp(2\pi\mathrm{i}j/a_i)$. The assertion follows from the Chinese
remainder theorem.

Fix $c\in\{1,2,3,4,5\}$. For $i\ne c$, two different values of
$(c-i)u_i$ have distance at least
\[
 2|c-i|c^{1/a_i}\sin(\pi/a_i)\geq 4/a_i\geq4/17
\]
and at most $40$, using $\sin x\geq 2x/\pi$ on $[0,\pi/2]$.
If two tuples differ in some coordinate with $i\ne c$, take the
largest such $i$. After division by $10^{4(i-1)}$, all lower terms
in the difference of the two $Y$-values have total modulus at most
$40/(10^4-1)<4/17$. Thus equality of the $Y$-values is equivalent to equality
of all the coordinates with $i\ne c$.

In particular all $Y$-values above $5$ are distinct. For each
$\zeta^D=1$ with $\zeta\ne1$, the polynomial $Y(\zeta t)-Y(t)$
is therefore nonzero. Its zeros form a finite set, and taking the
union over $\zeta$ proves generic injectivity. Homogenizing
$[1:X:Y]$ to degree $D+D/9$ gives a morphism from $\PP^1$,
since the term of highest degree in $Y$ has coefficient one. The morphism
is birational onto its image in characteristic zero and is its
normalization. Pulling back a general line gives $d=D+D/9=26180$.

On $X=i$ there are exactly $D/a_i$ image points with $a_i$
preimages each. No branch there comes from infinity. Since
$X'(t)\ne0$ on the fiber, each branch is smooth with local parameter
$X-i$. We have $du_j/dX=u_j/(a_jX)$, so the terms of $dY/dX$
with $j\ne i$ agree on all branches at a given point. The remaining
term is $10^{4(i-1)}u_i$, with distinct values. All these points
are ordinary. Every other term $m_j-2$ in \eqref{eq:adj} is
nonnegative, including those over infinity. Hence
\[
 \sigma_2(C)\leq 3\cdot26180-2-
     \sum_{i=1}^4\frac{D}{a_i}(a_i-2)
 =78538-78590=-52. \qedhere
\]
\end{proof}

\section{Short exponents and separation of orbits}\label{sec:arithmetic}

Fix $h\geq3$ and an integer $k\geq2$. Put $B=10k$, and let
$p_1,\ldots,p_k$ be distinct primes such that
\begin{equation}\label{eq:primes}
 p_i>B^h,\qquad p_i\equiv1\pmod h,\qquad D=\prod_{i=1}^k p_i.
\end{equation}
For a prime $p$, let $\mu_p\subset\Gm$ denote the group of $p$-th
roots of unity. We use the action of a subgroup $G\subset\FF_p^\times$
on $\mu_p$ by exponentiation. If $|G|=h$, then $1$ is fixed and
every other orbit has size $h$.

\begin{lemma}\label{lem:period}
Suppose $p>B^h$ and $G\subset\FF_p^\times$ has order $h$.
There are $h$ distinct nonzero integers $b_1,\dots,b_h$ reducing to
a single coset of $G$ in $\FF_p^\times$, with
\[
 |b_j|<p/B,\qquad \max_j b_j>0.
\]
Moreover, for $H(z)=\sum_{j=1}^h z^{b_j}$ and $z,z'\in\mu_p$,
\[
 H(z)=H(z')\quad\Longleftrightarrow\quad z'=z^g
                         \text{ for some }g\in G.
\]
\end{lemma}
\begin{proof}
Write $G=\{g_1,\ldots,g_h\}$ and let $[a]_p$ denote the representative
in $\{0,\ldots,p-1\}$. Distribute the $p$ vectors
\[
 p^{-1}\bigl([wg_1]_p,\ldots,[wg_h]_p\bigr),
 \qquad w\in\FF_p,
\]
among the $B^h$ half-open cubes of side $1/B$ partitioning $[0,1)^h$.
Subtract two distinct vectors in the same cube and multiply by $p$.
The coordinates have the required bounds and reduce to a nonzero
multiple of the $g_j$. Reverse the subtraction if necessary.

The sum $H$ is constant on each orbit. For the converse, fix a
primitive $p$-th root $\zeta$ and write $z=\zeta^a$, $z'=\zeta^{a'}$.
Equality of the sums implies that
\[
 R(T)=\sum_{j=1}^h T^{[ab_j]_p}
             -\sum_{j=1}^h T^{[a'b_j]_p}
\]
vanishes at $\zeta$. Its degree is at most $p-1$, so $R$ is a
constant multiple of $1+T+\cdots+T^{p-1}$, the minimal polynomial
of $\zeta$ over $\mathbb Q$ by Eisenstein's criterion after
translation by $1$. Since $R(1)=0$, we have $R=0$. Thus the two
multisets of residues agree. If one of $a,a'$ is zero, both are.
Otherwise equality of the two scaled cosets gives $a'/a\in G$.
\end{proof}

For each $i$ take the subgroup $G_i$ of order $h$ in the cyclic
group $\FF_{p_i}^\times$. Use Lemma~\ref{lem:period} to choose
$b_{ij}$, and put
\[
 H_i(z)=\sum_{j=1}^h z^{b_{ij}},\qquad r_i=\max_j b_{ij}.
\]
These sums of roots of unity serve two purposes. They separate the
orbits on the selected fibers, and their exponents occupy short
intervals. The next lemma uses the latter fact to obtain a section
of prescribed highest exponent.

\begin{lemma}\label{lem:arithmetic}
There is an even integer $m$ with $2D<m<4D$ and $\gcd(m,D)=1$
such that, on setting
\begin{equation}\label{eq:ML}
 M=mD,\qquad L=M/2+D,\qquad R=\sum_{i=1}^k (M/p_i)r_i,
\end{equation}
one has $0<R<M/10$ and $L-1-R=qD$ for an integer $q\geq0$.
\end{lemma}
\begin{proof}
Prescribe
\[
 m(D/p_i)r_i\equiv-1\pmod{p_i}\qquad (1\leq i\leq k).
\]
Each coefficient of $m$ is invertible modulo $p_i$. These conditions,
together with evenness, specify one class modulo $2D$ because $D$
is odd. The class is prime to $D$, so it has a representative in
the indicated open interval. In $R$ every summand except the
$i$-th is divisible by $p_i$. Hence $R\equiv-1\pmod D$.
The bound $R<kM/B=M/10$ follows from the exponent bounds. Since
$D\mid L$ by evenness of $m$ and $L-1>M/10$, the assertion follows.
\end{proof}

\section{An unramified map with prescribed fibers}\label{sec:space}

Equip $\PP^1_{\CC}$ with the antiholomorphic involution
$\tau(t)=1/\overline t$, interchanging $0$ and $\infty$.
Its fixed locus is the unit circle $\T$. This real form is
$\PP^1_{\RR}$, as is seen from the change of coordinates
$t=(s-\mathrm{i})/(s+\mathrm{i})$ for the usual conjugation on $s$.
For a Laurent polynomial $f$, write
$f^*(t)=\overline{f(1/\overline t)}$.

Choose pairwise distinct $c_1,\ldots,c_k\in\T$ and $\gamma_i\in\T$
with $\gamma_i^{p_i}=c_i$. Use the integers in
Lemma~\ref{lem:arithmetic} and define on $\Gm$
\begin{equation}\label{eq:vars}
 v=t^D,\qquad X=v^m=t^M,\qquad
 u_i=t^{D/p_i},\qquad z_i=u_i^m/\gamma_i.
\end{equation}
Thus $u_i^{p_i}=v$ and $z_i^{p_i}=X/c_i$. Put
\begin{equation}\label{eq:sections}
 E_i=H_i(z_i),\qquad
 W_i=(X-c_i)t^{-M/2}u_i,\qquad
 U=t^{qD}\prod_{i=1}^k E_i .
\end{equation}
Let $V$ be the complex span of the following Laurent polynomials
and their stars.
\begin{equation}\label{eq:V}
 1,\ v,\ v^2,\ v^3,\ t^L,\ U,\ E_i,\ W_i\quad(1\leq i\leq k).
\end{equation}
In particular $t^{-L}$ belongs to $V$. The four powers of $v$
will allow us to check the projection conditions using only cubic
polynomials.

\begin{proposition}\label{prop:space}
The system $V$ defines a real morphism
$\phi:\PP^1\longrightarrow\PP(V^\vee)$ with
$\phi^*\OO(1)\simeq\OO_{\PP^1}(2L)$.
Its differential is everywhere nonzero. Apart from singleton
fibers, it has precisely
\begin{equation}\label{eq:number}
 N=\sum_{i=1}^k \frac{M}{p_i}\,\frac{p_i-1}{h}
\end{equation}
fibers, each consisting of $h$ distinct points of $\T$. At any
one of these fibers the $h$ tangent lines in the target are
pairwise distinct.
\end{proposition}

\begin{proof}
\emph{Degree and real structure.}
All exponents in \eqref{eq:V} are in $[-L,L]$. Indeed $3D\leq L$,
the exponents of $W_i$ are $\pm M/2+D/p_i$, and those of $E_i$
have absolute value less than $M/B$. In $U$ every exponent lies in
\[
 \bigl(qD-M/10,\ qD+R\bigr]=\bigl(qD-M/10,\ L-1\bigr].
\]
The coefficient at $L-1$ is nonzero, since the unique largest
exponent in every $E_i$ must be used to attain it. This argument
also bounds the exponents of the starred sections by symmetry.

Identify $t^a$ with the binary form $T^{L+a}S^{L-a}$ of degree
$2L$, where $t=T/S$. There is no common zero, since $T^{2L}$
and $S^{2L}$ both occur. Thus $V$ gives the stated morphism and
pullback. Conjugating the coefficients and exchanging $T,S$ acts by
star. The fixed real subspace of this antilinear involution spans
$V$ over $\CC$, so in a fixed real basis the morphism commutes
with $\tau$ on the source and ordinary conjugation on the target.

\emph{The differential.}
At $t=\infty$ the ratio $U/t^L$ has a simple zero by the leading
term just computed. At zero the same holds for $U^*/t^{-L}$.
The two images are distinct by $t^{\pm L}$, and both are disjoint
from $\phi(\Gm)$ by the section $1$, whose binary form is $T^LS^L$.
On $\Gm$ we use the affine chart of this section, in which
$dv/dt=Dt^{D-1}\ne0$.

\emph{The fibers.}
On the same chart two points with equal image must have the same
$v$. For fixed $v\ne0$ the tuples $(u_1,\ldots,u_k)$ run bijectively
through the independent choices of roots $u_i^{p_i}=v$, by the
Chinese remainder argument in Proposition~\ref{prop:short}.
Both $t^{M/2}=v^{m/2}$ and $t^L=v^{m/2+1}$ are determined by $v$.

If $X\notin\{c_1,\ldots,c_k\}$, the $W_i$ recover all $u_i$.
On $X=c_i$ the $W_j$ with $j\ne i$ recover all the other
coordinates and $W_i=0$. For each fixed choice of $v$ and of
these other coordinates, $u_i\mapsto z_i$ bijects the $p_i$
possible roots with $\mu_{p_i}$, since $\gcd(m,p_i)=1$.
By Lemma~\ref{lem:period}, $E_i$ distinguishes exactly the
$G_i$-orbits on $\mu_{p_i}$. No other section separates members
of an orbit. For $U$ this follows from \eqref{eq:sections} and
$t^{qD}=v^q$. For the stars it follows from $|t|=1$ on $X=c_i$,
where $f^*(t)=\overline{f(t)}$.

There are $m$ choices of $v$ over $c_i$ and $D/p_i$ choices
of the other $u_j$ for each $v$. Each such choice gives
$(p_i-1)/h$ nonsingleton orbits. This proves \eqref{eq:number}
and shows that $\phi$ is generically one-to-one.

\emph{Tangents at the identified points.}
The function $X=v^m$ is regular on the affine target chart and
has nonzero derivative along each branch. Normalize each tangent
vector by $dX=1$. At a point over $X=c_i$ we have
\[
 \frac{dW_i}{dX}=t^{-M/2}u_i=v^{-m/2}u_i.
\]
These values are pairwise distinct within each identified orbit,
so the normalized vectors, and hence the tangent lines, are distinct.
\end{proof}

\section{Projection to the plane}\label{sec:plane}

Let $\Gamma=\phi(\PP^1)$ and let $Z\subset\Gamma$ be the finite set
of images of the nonsingleton fibers in Proposition~\ref{prop:space},
together with $\phi(0)$ and $\phi(\infty)$. We first keep all points
of $Z$ separate from the rest of the image. Away from $Z$ we can
also rule out any new identification within a single $v$-fiber.
This reduces the study of new coincidences to points with distinct
$v$-values. The argument below verifies the needed special case of
the trisecant principle directly. For the classical trisecant lemma
and generalizations see \cite{KKT}.

\begin{lemma}\label{lem:jets}
Let $t_1,\ldots,t_s\in\Gm$ have pairwise distinct values of $v$.
At each $t_j$ take the evaluation functional on $V$ and optionally
also the derivative functional $f\mapsto f'(t_j)$. If the number
of functionals is at most four, they are linearly independent.
\end{lemma}
\begin{proof}
Restrict to $\Span_{\CC}\{1,v,v^2,v^3\}$. Write $e_j=2$ if we take
the derivative at $t_j$ and $e_j=1$ otherwise. A polynomial $P(v)$
of degree at most three belongs to the common kernel precisely when
it is divisible by $\prod_j(v-v(t_j))^{e_j}$, since $v'(t_j)\ne0$.
The kernel has dimension $4-\sum_j e_j$.
\end{proof}

\begin{proposition}\label{prop:projection}
There is a nonempty Zariski open set of triples of sections of $V$ giving
plane maps birational onto their images that preserve the $N$
specified fibers as ordinary $h$-fold points and have only ordinary
nodes as additional singularities. The triples may be chosen real.
The resulting plane curves have degree $2L$.
\end{proposition}

\begin{proof}
Write $W=V^\vee$ and $\A=\Hom_{\CC}(W,\CC^3)$. A triple of sections
corresponds to a linear map $A\in\A$. A point of the source is
represented by a nonzero local lift $w(t)\in W$ of $\phi(t)$.
In the chart of the section $1$ we use $w(t)(f)=f(t)$.
The two-dimensional space $\Span\{w(t),w'(t)\}$ represents the
projective tangent line of this branch, independently of the lift
or local parameter.

We give the incidence counts over $\CC$. For a fixed subspace of
$W$, restriction from $\A$ to linear maps on the subspace is
surjective. On a $b$-dimensional subspace the condition of rank at
most $a$ has codimension $(3-a)(b-a)$ for $a\leq\min(3,b)$.
Indeed, a map of rank $a$ is determined by an $a$-dimensional image,
with $a(3-a)$ parameters, and a surjection onto it, with $ab$
parameters. The locus of smaller rank has smaller dimension. For the
conditions below, the subspaces vary algebraically on locally closed
parameter sets. On a chart where a fixed maximal minor of a chosen
frame is invertible, the frame can be completed to a basis by
coordinate vectors. In this basis the conditions concern just the
specified columns of $A$. Thus a condition of codimension $c$
with at most $s$ parameters gives an incidence of dimension at most
$\dim\A+s-c$. When $s<c$, the closure of its image in $\A$ is
proper. We will use only finitely many such exclusions.

\smallskip
\noindent\emph{Base points and tangent directions.}
The condition $Aw(t)=0$ has codimension three for fixed $t$.
Rank at most one on the tangent space $\Span\{w(t),w'(t)\}$
has codimension two. As $t$ varies in one dimension both conditions
are avoided by general $A$. Thus the plane map is defined everywhere
and has nonzero differential. For any two branches in a specified
fiber, their tangent lines span a projective plane by
Proposition~\ref{prop:space}. Requiring rank three on its
three-dimensional vector space preserves the two directions.
There are only finitely many such pairs.

\smallskip
\noindent\emph{Pairs.}
Two distinct points of $\Gamma$ have independent lifts. Their
coincidence after projection imposes rank at most one on their span,
of codimension two. The family of pairs with one member in $Z$ has
dimension at most one. So does the family outside $Z$ with the same
$v$-value, since $t\mapsto v(t)$ is finite on $\Gm$. No such pair
is identified by general $A$. In particular the parameter $0$ is the unique preimage
of its plane image.

\smallskip
\noindent\emph{Triples.}
If three distinct points of $\Gamma$ project to one point, they
must now lie outside $Z$ and have three distinct $v$-values.
Their three lifts are independent by Lemma~\ref{lem:jets}.
Rank at most one on their span has codimension four, while the
triple varies in at most three dimensions. Hence no such triple
occurs.

\smallskip
\noindent\emph{Transversality.}
For any remaining pair with parameters $t_1,t_2$,
Lemma~\ref{lem:jets} gives four independent vectors
$w(t_1),w(t_2),w'(t_1),w'(t_2)$. The images of the first two
vectors being proportional and nonzero imposes codimension two.
Conditionally on these images, the two derivative images vary
freely modulo the common line in $\CC^3$. The resulting two vectors
in the two-dimensional quotient are dependent in codimension one,
by the determinant equation. This would be necessary for the two
projected tangent lines to agree. The total codimension is three,
greater than the dimension of the family of pairs.

\smallskip
There is a common nonempty open set of choices since $\A$ is
irreducible. In real bases the real matrices are Zariski dense
in $\A$, so one may take $A$ real. For such a choice, factor the plane map through the
normalization of its reduced image. The first map in this factorization
is a finite surjective morphism of smooth projective curves. The
fiber of this first map through $0$ consists only of $0$, and the
ramification index there is one since the composite has nonzero
differential. The degree, equal to the sum of the ramification
indices in this fiber over $\CC$, is therefore one
\cite[Chapter~IV, \S 2]{Hartshorne}. This proves birationality,
and the plane map is the normalization map.
In particular the normalization over $\RR$ is the chosen real form
of $\PP^1$, isomorphic to $\PP^1_{\RR}$. Over $\CC$ each preimage
corresponds to one branch, which is smooth by the
nonvanishing differential. Consequently a singleton fiber gives a
smooth point, every new double fiber gives a node, and each original
$h$-element fiber gives an ordinary $h$-fold point with no further
branches. All preimages in the latter fibers are real, so conjugation
fixes each branch. Finally the plane linear system has no base point
and pulls a line back to a divisor of degree $2L$. Birationality
gives the same degree for the image.
\end{proof}

\section{Counting the multiple points}\label{sec:count}

Combining Propositions~\ref{prop:space} and~\ref{prop:projection},
for any choice of primes in \eqref{eq:primes} we have
\begin{equation}\label{eq:ratio}
 d=(m+2)D,\qquad
 N_h(C)=\frac{mD}{h}\sum_{i=1}^k\left(1-\frac1{p_i}\right),
 \qquad
 \frac{N_h(C)}{d}
 =\frac{\sum_{i=1}^k(1-1/p_i)}{h(1+2/m)}.
\end{equation}
This formula already gives a finite construction with $h=3$ and
$\sigma_2<0$. Take $k=10$ and ten distinct primes $p_i>10^6$
congruent to $1$ modulo $3$. Such primes exist by Dirichlet's theorem.
As $m>2D>2\cdot10^6$, we obtain
\[
 \frac{N_3(C)}{d}>
 \frac{10(1-10^{-6})}{3(1+10^{-6})}>3.
\]
Thus $\sigma_2(C)=3d-2-N_3(C)<-2$. Only the sharper asymptotic
in Theorem~\ref{thm:main} needs a quantitative result on primes.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Keep $h$ fixed and let $k\to\infty$. Set $x=(10k)^h$.
By the prime number theorem in arithmetic progressions for the
fixed modulus $h$ \cite{Davenport}, the number of primes
$p\in(x,2x]$ with $p\equiv1\pmod h$ is asymptotic to
$x/(\varphi(h)\log x)$, where $\varphi$ is Euler's totient.
This exceeds $k$ for all sufficiently large $k$. Take any $k$
of these primes. The preceding construction gives the two assertions
about the singularities and their reality. Moreover,
\[
 \log D=k\log x+O(k)=hk\log k+O_h(k).
\]
Since $2D<m<4D$ and $\sum_i p_i^{-1}\le k/x$, formula \eqref{eq:ratio} yields
\[
 \log d=2\log D+O(1)\sim 2hk\log k,\qquad
 \log\log d\sim\log k,\qquad \frac{N_h(C)}d\sim\frac{k}{h}.
\]
Eliminating $k$ gives \eqref{eq:main}.
\end{proof}

\begin{remark}
The coefficient in \eqref{eq:main} describes the choice of primes
in this proof. No optimality is asserted. In particular the
construction gives a lower bound along a sequence of degrees and
does not prescribe curves for every sufficiently large degree.
\end{remark}

\end{document}